\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Every Time-Preserving Conjugacy Between Smooth Contact Anosov Flows Is Smooth},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[Conjugacies between smooth contact Anosov flows]{Every Time-Preserving Conjugacy Between Smooth Contact Anosov Flows Is Smooth}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25645756}{December 26, 2026, 03:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JXVKW.SJWNG}{mathpreprints.org/JXVKW.SJWNG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Every time-preserving topological conjugacy of smooth Anosov Reeb
flows on closed manifolds is a smooth diffeomorphism preserving the
contact forms. No pinching or regularity of the Anosov splitting
beyond that supplied by hyperbolicity is required. At each periodic
orbit we extract a stationary value from the temporal function of
stable and unstable plaques. Successive symplectic changes of
coordinates recover the two axis maps even when the return map has
resonances or Jordan blocks. Interpolation on plaques centered on a
single periodic orbit gives derivative bounds independent of the
orbit. As a consequence, the marked length spectrum of a closed
negatively curved Riemannian manifold determines its Liouville
current and its Riemannian volume.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/JXVKW.SJWNG}{mathpreprints.org/JXVKW.SJWNG} and \href{https://github.com/david44hello/paper_smooth_conjugacy_contact_anosov_flows/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 03:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25645756}{doi:10.5281/zenodo.25645756} (latest \href{https://doi.org/10.5281/zenodo.25645755}{25645755}) \textperiodcentered{} \href{https://github.com/david44hello/paper_smooth_conjugacy_contact_anosov_flows/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 10:40 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25653706}{doi:10.5281/zenodo.25653706} \textperiodcentered{} \href{https://github.com/david44hello/paper_smooth_conjugacy_contact_anosov_flows/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{Lean 4 source: {\urlstyle{same}\scriptsize\url{https://github.com/david44hello/paper_smooth_conjugacy_contact_anosov_flows/tree/main/lean}}}
\setcounter{footnote}{2}

\section{Introduction}
A time-preserving conjugacy sends each trajectory to a trajectory
with the same clock. In a contact flow this clock measures an area.
Four short stable and unstable arcs can
project to a closed rectangle in a transverse disk. The signed area
of the rectangle determines the time displacement between the
two endpoints of the lifted path. We show that these displacements determine
the smooth structure of the flow.

Throughout, smooth means $C^\infty$. A contact form $\alpha$ on a
manifold $M$ of dimension $2d+1$ satisfies
$\alpha\wedge(d\alpha)^d\ne0$ everywhere. Its Reeb vector field $X$
is specified by $\alpha(X)=1$ and $\iota_Xd\alpha=0$. Its flow
$\varphi^t$ preserves $\alpha$. We call it Anosov if there is a
continuous invariant splitting
\[
 TM=E^s\oplus\mathbb RX\oplus E^u
\]
with uniform exponential contraction on $E^s$ in positive time and
on $E^u$ in negative time.

\begin{theorem}\label{thm:main}
Let $(M,\alpha)$ and $(M',\alpha')$ be closed smooth contact
manifolds of dimension $2d+1$, $d\ge1$, with smooth contact forms
whose Reeb flows $\varphi^t,{\varphi'}^t$ are Anosov.
Suppose a homeomorphism $h:M\to M'$ satisfies
\[
 h\circ\varphi^t={\varphi'}^t\circ h\qquad(t\in\mathbb R).
\]
Then $h$ is a smooth diffeomorphism and $h^*\alpha'=\alpha$.
\end{theorem}

In particular the linear return maps at corresponding periodic
orbits are symplectically conjugate on the contact hyperplanes.
The conjugacy preserves the full contact volume. Applied to geodesic
flows, the theorem shows the following for closed negatively curved
Riemannian manifolds with the same marked length spectrum: the marking
identifies their Liouville currents and their volumes agree
(Corollary~\ref{cor:mls}).
Whether equal marked lengths imply an isometry of the base manifolds
in general is a further question.

\subsection*{Earlier results.}
In dimension three, Feldman and Ornstein \cite[Theorem~5.2]{FO}
established $C^1$ regularity under their hypotheses. For smooth contact
Anosov flows in dimension three, smooth conjugacy was already known (see
\cite[Section~1]{GRH1} and \cite[Theorem~1.1]{GRH3}).
For contact flows with $C^1$ Anosov splitting, Hamenst\"adt
\cite{Ha93} established regularity of the conjugacy. Gogolev and
Rodriguez Hertz \cite{GRH1,GRH} developed matching and bootstrap
arguments, obtaining smooth conjugacy for two $2$-pinched contact
Anosov flows \cite[Corollary~1.13]{GRH}. In dimension three
there is also a rigidity theorem for volume-preserving Anosov flows
with a suspension alternative \cite[Theorem~1.1]{GRH3}.
Theorem~\ref{thm:main} holds in every dimension $2d+1\ge3$, and both
invariant distributions can be merely H\"older continuous.

Our local argument builds on D'Ambrosio's study of marked length
spectrum rigidity \cite[Section~4]{DA}. That paper expands the temporal
function along a periodic return in symplectic normal form and
deduces smoothness along the two periodic leaves under a
nonresonance condition. We use its normal form and boundary problem
in a local section, giving the details in
Sections~\ref{sec:local}--\ref{sec:expansion}. Our use of the
coefficients differs at resonances. For instance, if a multiplier
is the square of another, a term linear in one stable coordinate
and a term quadratic in a slower coordinate may have exactly the
same exponential dependence on the number of iterates.

\subsection*{How we treat coincident rates.}
For each complex exponential we evaluate its polynomial coefficient
at zero and then group by modulus. This retains a stationary value
involving only the two families of Lagrangian graphs. We recover
the coordinates in order of contraction, starting with the slowest
block. At each step we also match the lower Taylor terms of both
families of graphs. Leaving those terms unmatched would allow their
interactions to enter later coefficients. The changes of coordinates
used to match them preserve the entire stationary value
(Section~\ref{sec:periodic}). Only finitely many weights are needed
at any one periodic orbit.

Finally we bound high derivatives on the plaques centered along
one periodic orbit at a time. Contraction controls the highest
derivative, while a common modulus of continuity controls the products
of lower derivatives by interpolation. This yields uniform estimates
without any uniformity assumption on the periodic normal forms.
Density and Journ\'e's lemma finish the argument in
Section~\ref{sec:global}.

\section{The local time displacement and the return map}\label{sec:local}

\subsection{A rectangle in a section}
Fix a periodic point $x$, and take a small smooth transverse disk through it.
Write $0$ for $x$ in the disk, $P$ for the germ of the return after one
period and $\omega$ for the restriction of $d\alpha$. Projection along
short flow arcs identifies the tangent bundle of the section with
$TM/\mathbb RX$, where $X$ is the Reeb vector field. The form $d\alpha$
descends to this quotient and is flow invariant. Hence $\omega$ is
symplectic and $P$ preserves it, even though the return time varies.
The derivative at $0$ is hyperbolic. The analogous objects at $h(x)$
are denoted by primes.

The weak stable and weak unstable foliations cut the disk in two
transverse foliations. Their plaques are smooth Lagrangian disks.
Indeed, $\alpha$ and $d\alpha$ vanish on the strong stable bundle by
invariance and forward contraction, and on the strong unstable bundle
by backward contraction. The two projected subbundles are complementary
and isotropic, hence both have dimension $d$. We use the local manifold
theorem for these plaques (see also Section~\ref{sec:global}).
The stable and unstable plaques through zero are the local invariant
manifolds of $P$.

Projecting $h$ along the target flow gives a homeomorphism of section
germs $\psi$. The analogous projection for $h^{-1}$ gives its inverse.
The periods agree, so $\psi P=P'\psi$ as germs by uniqueness of the
nearby intersection at times close to the period. Uniform continuity of
$h$ and $h^{-1}$ preserves convergence of forward and backward orbits
with synchronous time. Thus $h$ carries strong leaves to strong leaves
and $\psi$ carries the two plaque families to their counterparts.
Here and below we shrink disks so the local statements hold. For example,
a path on one leaf remaining in a foliation box lies on one plaque,
since the transverse coordinates of the leaf there are countable.

For $p$ on the stable axis and $q$ on the unstable axis let $z$ be the
intersection of the unstable plaque of $p$ and the stable plaque of $q$.
Take the oriented boundary $0,p,z,q,0$ along these plaques. If
$d\lambda=\omega$ in the disk, put
\[
 T(p,q)=\oint_{0,p,z,q,0}\lambda .
\]
The primitive restricts to an exact form on each plaque and any
two primitives differ by an exact form on the disk. Thus the integral
is independent of paths and primitive. In flow coordinates the contact form is
$dt+\alpha|_{\mathrm{disk}}$. On each local weak plaque $\alpha$ is
closed because $d\alpha$ vanishes there. The local level sets of a
primitive are exactly the strong plaques, since its derivative in
the flow direction is one and in the strong directions it is zero.
Lifting the four sides along strong leaves
therefore gives final time displacement $-T(p,q)$. The displacement
is preserved even for a homeomorphism. In fact each lifted side remains
in a single strong plaque under $h$, and within a flow box the endpoint
over a specified projected point of that plaque is unique. Thus no
integration along a nonsmooth image curve is needed. Writing $h_s,h_u$
for the axis maps induced by $\psi$, we obtain
\begin{equation}\label{eq:temporal}
 T(P^k p,q)=T'({P'}^k h_s(p),h_u(q))\qquad(k\geq0)
\end{equation}
for sufficiently small $p,q$, since the stable iterates remain local.
The projections between the strong plaques through $x$ and the two
axes are smooth local diffeomorphisms, and likewise in the target.

\subsection{A symplectic normal form of prescribed finite regularity}
We use the normal form in \cite[Lemma~4.2]{DA}. We give details,
including the finite differentiability step of
Banyaga, de la Llave and Wayne \cite{BLW}, to specify the local
hypotheses and the role of Jordan blocks.

\begin{lemma}\label{lem:normal}
Given any sufficiently large finite integer $r$, there are $C^r$
symplectic coordinates $(s,u)$ with form $\sum_i ds_i\wedge du_i$
in which
\[
 P=S\circ\Phi^1,\qquad S(s,u)=(D_\mu s,D_\mu^{-1}u).
\]
Here we display the coordinates after complexifying and taking dual
eigenbases for the semisimple part $S$ of $DP(0)$, with
$D_\mu=\operatorname{diag}(\mu_i)$ and $0<|\mu_i|<1$.
Complex conjugation pairs the nonreal coordinates. The map $\Phi^\tau$
is the local Hamiltonian flow of a real polynomial
\[
 H=\sum_{\alpha,\beta} c_{\alpha\beta}s^\alpha u^\beta,\qquad
 |\alpha|,|\beta|\geq1,\qquad \mu^\alpha=\mu^\beta ,
\]
with nilpotent linear Hamiltonian vector field at zero.
In particular $S$ commutes with $\Phi^\tau$, and the two axes are
$u=0$ and $s=0$.
\end{lemma}

\begin{proof}
First we recall why a sufficiently high common jet suffices. We work in
Darboux coordinates, so the symplectic form is constant. Suppose
$P_0,P_1$ are smooth symplectic germs with common hyperbolic linear
part $A$ and equal jets through degree $K$. Set $E=P_0^{-1}P_1$.
The path $E_\tau(z)=\tau^{-1}E(\tau z)$ extends smoothly to the
identity at $\tau=0$ and is symplectic. For $P_\tau=P_0 E_\tau$
the velocity $\partial_\tau P_\tau\circ P_\tau^{-1}$ is locally
Hamiltonian, say $X_{f_\tau}$, with $f_\tau(0)=0$ and vanishing jet
through $K$. We use $\iota_{X_f}\omega=df$.
It is enough to solve
\begin{equation}\label{eq:flat}
 a_\tau-a_\tau\circ P_\tau^{-1}=f_\tau
\end{equation}
with $a_\tau$ continuous in $C^{r+1}$ and $da_\tau(0)=0$.
For then the flow $U_\tau$ of $X_{a_\tau}$ starting at the identity
and $P_\tau U_\tau P_0^{-1}$ have the same velocity and initial value.
This gives the desired $C^r$ symplectic conjugacy.

For clarity, a cone decomposition gives a local solution. Use adapted
Euclidean norms on the stable and unstable linear spaces so
$\|A_s\|,\|A_u^{-1}\|<1$. Cut off $P_\tau-A$ on a small ball to
obtain global diffeomorphisms $Q_\tau$ uniformly $C^1$-close to $A$.
Indeed the nonlinear part then has arbitrarily small Lipschitz norm,
so solving for an inverse is a contraction after applying $A^{-1}$.
On $|s|\le 2|u|$ the forward map preserves this cone and expands
$|u|$ by a fixed factor $\rho>1$. The inverse does the same for $|s|$
on $|u|\le 2|s|$. Both follow from the strict linear inequalities
and smallness of the perturbation. Extend $f_\tau$ with a smooth cutoff
and split it by a smooth degree-zero partition away from the origin
as $f_\tau^u+f_\tau^s$, supported in these respective cones.
Derivatives of order $i\le r+1$ of the two terms are
$O(|z|^{K+1-i})$ near zero, by Taylor's formula and homogeneity, and
the terms extend by zero there. Put
\[
 a_\tau=\sum_{j\ge0}f_\tau^u\circ Q_\tau^{-j}
              -\sum_{j\ge1}f_\tau^s\circ Q_\tau^{j}.
\]
If the first summand or one of its derivatives can be nonzero,
$|Q_\tau^{-j}z|\le C\rho^{-j}|z|$ by forward invariance, with the
reverse estimate for the second. For any $\Lambda>1$ strictly above
the two uniform first derivative bounds, derivatives of order
$i=1,\ldots,r+1$ of $Q_\tau^{\pm j}$ are bounded by
$C_i\Lambda^{ij}$. This follows inductively by the chain rule,
summing the geometric bound for the terms with lower derivatives.
In particular, on each fixed compact set $K_0$,
\[
 \|D^i(f_\tau^u\circ Q_\tau^{-j})\|_{C^0(K_0)}
 \le C_{K_0,i}\Lambda^{ij}\rho^{-j(K+1-i)}
 \qquad(0\le i\le r+1),
\]
and the same bound applies to $f_\tau^s\circ Q_\tau^j$.
Choose $K$ so $\Lambda^{r+1}\rho^{-(K-r)}<1$, using $\rho,\Lambda$
fixed in advance from $A$. On compact sets both series then converge
uniformly through order $r+1$, continuously in $\tau$, and telescope
to \eqref{eq:flat} locally. Their first and second differentials vanish at zero, so
$DU_\tau(0)=I$.

It remains to construct the jet to which we apply this argument.
Start in Darboux coordinates and write $A=S A_u^{\rm un}$ for the
commuting semisimple and unipotent factors. They are symplectic, since
generalized eigenspaces can pair only for reciprocal eigenvalues.
The stable and unstable subspaces are in duality. In these bases one
can arrange by a symplectic change tangent to the identity that the
$K$-jet of $P$ commutes with $S$. Here are the details. Factor
$A^{-1}P$, to the desired order, into successive time-one maps with
homogeneous Hamiltonians of degrees $3,\ldots,K+1$. At each step the
first nonidentity homogeneous term of a symplectic germ tangent to
the identity is a Hamiltonian vector field, by the first nonzero
part of the symplectic identity and the Poincar\'e lemma. Removing
its flow increases the order. Conjugation by the time-one map of
a Hamiltonian $F$ of degree $m$ changes the degree-$m$ Hamiltonian
by $F-F\circ A$ for the choice of conjugation $P\mapsto
(\Phi_F^1)^{-1}P\Phi_F^1$. Lower degrees are unchanged.
On the nonidentity eigenspaces of pullback by $S$ this operator is
invertible, since the remaining factor is unipotent. Eliminate
those components in increasing order, respecting complex conjugation.

Now $S^{-1}P$ has unipotent linear part. Its pullback on polynomials
modulo terms of degree $>K$ is unipotent by the degree filtration.
Taking its powers by the finite binomial formula gives polynomial
dependence on the exponent. The multiplicative, composition, and
symplectic jet identities hold at all nonnegative integers and thus
identically (the symplectic identity is through degree $K-1$).
Differentiating this one-parameter group at zero yields a polynomial
vector field through degree $K$, symplectic through degree $K-1$,
with nilpotent linear part. Its contraction with $\omega$ is a closed
polynomial one-form, so the field is $X_H$ for a polynomial of degree
at most $K+1$. It commutes with $S$, whence $H\circ S=H$ on choosing
zero constant. This is precisely the monomial condition in the
statement, and it excludes all pure monomials. The time-one map
recovers the prescribed unipotent jet. Applying the common-jet argument
to this model composed with $S$ and the normalized germ proves the
claim. The model preserves the axes and they are its local invariant
manifolds by hyperbolicity.
\end{proof}
\section{A stationary value determined by the times}\label{sec:expansion}

We use the boundary value method of D'Ambrosio
\cite[Section~4.2, especially Lemma~4.3]{DA}. We need information
also at products of several stable multipliers. Instead of separating
linear from nonlinear terms in the time sequence, we retain the
constant term of the polynomial at \emph{each} exponential rate.
The result is a critical value that does not involve the Hamiltonian
of the return map.

In the coordinates of Lemma~\ref{lem:normal}, let the unstable plaque
of $(p,0)$ and the stable plaque of $(0,q)$ have equations
\[
 s=\nabla F_p(u),\qquad u=\nabla G_q(s),
 \qquad F_p(0)=G_q(0)=0 .
\]
Indeed these Lagrangian disks are graphs over neighborhoods of zero
by transversality, and the corresponding one-forms are closed.
In particular $\nabla F_p(0)=p$, $\nabla G_q(0)=q$. All differentiations
are within individual disks. Put $w_i=-\log|\mu_i|$ and
$D=\operatorname{diag}(t^{w_i})$, where $t$ is formal. The diagonal
operator $D$ acts by real scalars in real bases of the weight spaces.

\begin{lemma}\label{lem:stat}
Fix $B>0$ and choose the two normal forms with finite regularity
sufficiently high for this $B$. For each sufficiently small $p,q$, the
coefficients through exponent $B$ of
\begin{equation}\label{eq:stat}
 \operatorname*{stat}_{s,u}\big\{F_p(Du)+G_q(s)-s\cdot u\big\}
\end{equation}
agree with their primed counterparts at $h_s(p),h_u(q)$. Here the
primed form uses its own weights. A missing coefficient is read as zero.
The stationary value means substitution of the unique formal solution,
through weight $B$, of
\[
 s=D\nabla F_p(Du),\qquad u=\nabla G_q(s).
\]
\end{lemma}

The formal series use nonnegative sums of the finitely many positive
weights on the two sides. There are only finitely many such sums below
each bound. After elimination of $s$, the right side for $u$ at weight
zero is $q$, and each subsequent coefficient uses only earlier ones.
This also specifies the meaning of \eqref{eq:stat} for potentials of
finite regularity, by truncating Taylor polynomials at sufficiently high
degree.

\begin{proof}
We work on one side and write $F=F_p$, $G=G_q$.
Let $\theta=\max_i|\mu_i|$. Choose an integer $N\ge2$ with
$\theta^N<e^{-B}$, and use $r\ge N+4$ in Lemma~\ref{lem:normal}.
The construction on the other side can use a larger $N$ if needed.

\subsection*{A rescaled boundary problem}
Let $\delta_i=\mu_i^k$, with $\delta$ also denoting the diagonal
matrix. Write
\[
 \Phi^\tau(z_0)=(a(\tau),\delta b(\tau)),\qquad 0\le\tau\le k .
\]
We seek $z_0$ on the first graph with $P^k z_0$ on the second.
Since $P^k z_0=(\delta a(k),b(k))$ along a local orbit, the conditions are
\begin{equation}\label{eq:end}
 a(0)=\nabla F(\delta b(0)),\qquad b(k)=\nabla G(\delta a(k)).
\end{equation}
In complex coordinates the equations are
\begin{align}
 \dot a_i&=\sum_{\beta_i>0} c_{\alpha\beta}\beta_i
       a^\alpha b^{\beta-e_i}\delta^{\beta-e_i},\nonumber\\
 \dot b_i&=-\sum_{\alpha_i>0} c_{\alpha\beta}\alpha_i
       a^{\alpha-e_i} b^\beta\delta^{\alpha-e_i}.
 \label{eq:rescale}
\end{align}
Both sums range over the monomials of $H$ with the displayed restriction,
and $\delta^\gamma=\prod_i\delta_i^{\gamma_i}$.
The second equation uses $\delta^\beta=\delta^\alpha$ to avoid
negative powers. These are real equations in conjugation-paired
coordinates. Taylor expansions below in complex coordinates are just
the complexified Taylor polynomials of real functions.

Write the terms independent of $\delta$ in \eqref{eq:rescale} as
$Y(a)$ and $Z(b)$ and the respective remainders as $R$ and $L$.
The flows $Y_\tau,Z_\tau$ of $Y,Z$ are polynomial in time and initial
value. In fact their linear parts are nilpotent on each common
multiplier space, and any nonlinear term in component $i$ involves
only variables with weights strictly smaller than $w_i$.
This follows from $\mu^\alpha=\mu^\beta$ when one multi-index
is $e_i$. Successive variation of constants in increasing order
of weight proves polynomiality, also for negative times.

Use $a(\tau)=Y_\tau(v(\tau))$ and $b(\tau)=Z_{\tau-k}(w(\tau))$.
In this proof $w(\tau)$ denotes a vector path, distinct from the scalar
weights $w_i$. Equations \eqref{eq:end}--\eqref{eq:rescale} become
\begin{align}
 v(\tau)&=\nabla F(\delta b(0))+
    \int_0^\tau (DY_\sigma(v(\sigma)))^{-1}R(a(\sigma),b(\sigma),\delta)
    \,d\sigma,\nonumber\\
 w(\tau)&=\nabla G(\delta a(k))-
    \int_\tau^k (DZ_{\sigma-k}(w(\sigma)))^{-1}L(a(\sigma),b(\sigma),\delta)
    \,d\sigma. \label{eq:fixed}
\end{align}
All inverse matrices in these integrals are polynomial by the
inverse flows. On a fixed small closed supremum ball about the
constant pair $(p,q)$ the paths $a,b$ and their derivatives with
respect to the input paths have polynomial bounds in $1+k$.
Each term of $R,L$ contains at least one $\delta_i$.
The mean value theorem on the endpoint graphs now shows that the
right side of \eqref{eq:fixed} differs from $(p,q)$ in norm by
at most $C(1+k)^C\theta^k$ and has Lipschitz constant at most
$C(1+k)^C\theta^k$. Here and below $C$ can increase, and can depend on
the chosen graphs and order. The estimates hold for large $k$, when
the endpoint arguments lie inside the graph domains.
Thus the system has a unique fixed point in this ball.

We check that the solution computes the local rectangle. For all
$0\le j\le k$, the candidates for the successive iterates are
\[
 z_j=(D_\mu^j a(j),D_\mu^{k-j} b(j)).
\]
The first coordinate has norm at most
$C_0\theta^j(1+j)^{C_0}(|p|+C(1+k)^C\theta^k)$, and the second has the
corresponding bound with $k-j,q$. The polynomial bounds here follow
from the fixed point estimate and $Y_\tau(0)=Z_\tau(0)=0$.
The constant $C_0$ only depends on the polynomial model on a fixed
ball. First choose the labels small, then take $k$ sufficiently large
for those labels. This puts every $z_j$ inside the chart.
Here $\Phi^\tau$ is computed using the polynomial Hamiltonian on the
whole coordinate vector space wherever its solutions exist.
The fixed point supplies such a solution on $[0,k]$. Its unscaled
coordinates need not stay small for this entire interval.
The $z_j$ are actual iterates since $\Phi$ commutes with $S$.
In particular, the segment of model flow needed to evaluate a
single step at each $z_j$ is local by continuous dependence for
time one.

For a connected path from $P^k(p,0)$ to this intersection, solve
\eqref{eq:fixed} with $G$ replaced by $\xi G$, $0\le\xi\le1$, and
center $(p,\xi q)$. The bounds are uniform in $\xi$ and the solutions
depend smoothly to the needed order on $\xi$ by contraction.
At $\xi=0$ the solution has $b=0$.
All starting points lie in the first graph and each intermediate
path stays local. Its image under $P^k$ therefore lies in the local
unstable plaque of $P^k(p,0)$, by invariance of the weak foliation
and connectedness in a foliation box. Its endpoint is on the graph
of $G$, as required. This argument avoids applying a long iterate to
an entire plaque of fixed size.

\subsection*{The primitive and its coefficients}
Use $\lambda=-u\cdot ds$. It vanishes on the axes and is invariant
under $S$. Cartan's formula gives
\[
 (P^k)^*\lambda=\lambda+dK_k,\qquad
 K_k(z_0)=\int_0^k\sum_{\alpha,\beta}
 (1-|\beta|)c_{\alpha\beta}\,a(\tau)^\alpha b(\tau)^\beta
                 \delta^\beta\,d\tau .
\]
Indeed the integrand before substitution is $H-u\cdot\partial_u H$
along $\Phi^\tau$. The formula holds along the path just constructed
by commutation, or by summing the primitives for its $k$ individual
steps. The primitive on the first graph is $F-u\cdot\nabla F$ and
that on the second is $-G$. Since $K_k(p,0)=0$, putting
$u_0=\delta b(0)$ and $s_1=\delta a(k)$ gives
\begin{equation}\label{eq:area}
 T(P^k p,q)=F(u_0)-u_0\cdot\nabla F(u_0)+K_k(z_0)+G(s_1).
\end{equation}

Up to error $O((1+k)^C\theta^{Nk})$, this expression is a finite
sum of $\delta^\gamma$ of degree $|\gamma|<N$ times polynomials in
$k$. To see this, iterate \eqref{eq:fixed} $N$ times from $(p,q)$.
The error is bounded by a polynomial times $\theta^{Nk}$ by the
contraction estimate, including after substitution into \eqref{eq:area}
since the derivatives there grow at most polynomially in $k$.
After the negative powers have been eliminated in \eqref{eq:rescale},
use independent formal variables $\delta_i$ in this polynomial
calculation. Relations among their exponential values will be imposed
when grouping coefficients, and every such relation preserves weight.
At each step replace endpoint functions by Taylor polynomials at
zero through degree $N$, and discard monomials of degree at least $N$
in $\delta$. Their errors have the same bound since each argument
is a polynomially bounded vector times $\delta$ and only finitely
many steps are used. Integrations of polynomials in $\tau,k$ from
$0$ to $\tau$ or $\tau$ to $k$ produce polynomials again.
The coefficient recursion is exact modulo degree $N$: differing
input paths of order $j$ give right sides differing first at order
at least $j+1$, by the explicit factors of $\delta$.

Group the result by distinct complex bases $\eta=\mu^\gamma$.
Thus each contribution is $\eta^k Q_\eta(k)$ for a polynomial
$Q_\eta$. Terms of modulus below $e^{-B}$ and the error together
are $o(e^{-Bk})$. Equality \eqref{eq:temporal} implies equality of
each polynomial for $|\eta|\ge e^{-B}$ on both sides, inserting
zeros as needed. Indeed, in the difference divide by the largest
remaining modulus to the $k$th power and the largest power of $k$
at that modulus. The sum of the resulting leading unit frequencies
tends to zero. Averaging against each conjugate frequency over the
first $m$ integers and sending $m$ to infinity kills all other
frequencies, so every leading coefficient vanishes. Descend through
the finite list.

Finally evaluate each such polynomial at $k=0$ and send each
exponential base $\eta$ to $t^{-\log|\eta|}$. This operation on the
coefficient algebra preserves sums and products through weight $B$,
including all relations between monomials with the same base.
No discarded monomial of degree at least $N$ has weight at most $B$.
In particular the operation is the substitution $\delta\mapsto D$
and $k\mapsto0$ in the polynomial calculation. It is performed
\emph{after} extraction of the coefficients from large integer times.
All endpoint integrals in \eqref{eq:fixed} and the integral in
\eqref{eq:area} then have length zero, and both polynomial flows at
the endpoints reduce to the identity. Writing $a,b$ for the
resulting endpoint vectors gives
\[
 a=\nabla F(Db),\qquad b=\nabla G(Da).
\]
Equation \eqref{eq:area} becomes $F(Db)-(Da)\cdot b+G(Da)$,
which is \eqref{eq:stat} with $s=Da$, $u=b$. The substitution has
the same effect on every conjugate pair, so the conclusion holds in
real dual coordinates. This proves the lemma.
\end{proof}
\section{Recovering the maps on periodic leaves}\label{sec:periodic}

\begin{proposition}\label{prop:leaf}
At every periodic point, $h$ restricts to smooth diffeomorphisms of the
strong stable and strong unstable leaves onto the corresponding leaves.
The same holds for $h^{-1}$.
\end{proposition}

We prove the proposition using only the stationary values of Lemma~\ref{lem:stat}
and changes of symplectic coordinates. The difficulty occurs when a weight
is a sum of smaller weights. The coefficient that detects a new coordinate
can then also involve the shapes of the plaques. We will match the Taylor
coefficients of the plaques as we go, before they can interfere with the
recovery of later coordinates.

\subsection{The information at a single weight}

Take the two normal form charts at corresponding periodic points and put
$B$ equal to the largest weight in either chart. Choose their finite
regularity as high as desired, in particular high enough for
Lemma~\ref{lem:stat} through $B$. Use the additive monoid generated by
the weights on \emph{both} sides. Only finitely many elements lie in
$[0,B]$, since the generators are positive. In either chart write $p_b$
for the stable coordinates of weight $b$, $q_b$ for their dual unstable
coordinates and $p_{<b},q_{<b}$ for the coordinates of weight less than $b$.
Missing blocks have dimension zero. The labels $p,q$ range independently
over neighborhoods of zero on the two axes.

Write $F_{p,b}$ for the sum of Taylor monomials of $F_p(u)$ of weight $b$
in $u$, giving $u_i$ weight $w_i$. Define $G_{q,b}$ in the same way in
the variable $s$. Thus
\[
 F_{p,b}(u)=p_b\cdot u_b+f_{p,b}(u_{<b}),\qquad
 G_{q,b}(s)=q_b\cdot s_b+g_{q,b}(s_{<b}),
\]
where $f_{p,b},g_{q,b}$ have ordinary degree at least two in the sense
that they contain no constant or linear terms. We will never differentiate
a coefficient in the label $p$ or $q$.

\begin{lemma}\label{lem:oneweight}
At each positive weight $b\le B$ the coefficient of $t^b$ in
\eqref{eq:stat} is
\begin{equation}\label{eq:oneweight}
 R_b+p_b\cdot q_b+f_{p,b}(q_{<b})+g_{q,b}(p_{<b}),
\end{equation}
where $R_b$ depends only on the blocks and Taylor terms of weights
strictly below $b$, evaluated at the same labels.
\end{lemma}

\begin{proof}
Use a parameter $\lambda$ to multiply all terms of weights at least $b$
in both potentials by $\lambda$, leaving the lower terms fixed. Call the
resulting potentials $F^\lambda,G^\lambda$. The critical equations are
\[
 s=D\nabla F^\lambda(Du),\qquad u=\nabla G^\lambda(s).
\]
Substitution in the second equation gives a unique formal solution for
$u$ by successive weights, since every occurrence of $u$ on the right
after substitution carries a positive power of $t$. In particular the
constant terms of $D^{-1}s$ and $u$ are the two linear coefficient vectors
of $F^\lambda$ and $G^\lambda$, respectively. Their blocks below $b$
are $p_{<b},q_{<b}$, and their blocks at $b$ are $\lambda p_b,\lambda q_b$.

At $\lambda=0$ we obtain $R_b$, since variables of weight at least $b$
are then absent from the two potentials and their critical coordinates
are zero. Differentiate the critical value with respect to $\lambda$.
Stationarity cancels the derivatives of the critical coordinates, leaving
\[
 (\partial_\lambda F^\lambda)(Du)+(\partial_\lambda G^\lambda)(s).
\]
For the coefficient at $b$, only the terms of weight exactly $b$ contribute,
and they use just the constant terms of $u$ and $D^{-1}s$. This gives
$2\lambda p_b\cdot q_b+f_{p,b}(q_{<b})+g_{q,b}(p_{<b})$.
Integration from zero to one proves \eqref{eq:oneweight}.
\end{proof}

\begin{remark}[An interaction at weight four]
To see why $R_b$ matters, consider weights $1,4$ and, writing
$p=(x,X)$ and $q=(y,Y)$, take
\[
 F_p(u)=x u_1+X u_2+a(p)u_1^2,\qquad
 G_q(s)=y s_1+Y s_2+c(q)s_1^2 .
\]
The first coordinates solve $s_1=tx+2at^2u_1$ and
$u_1=y+2cs_1$. Substitution gives the critical value
\[
 t^4XY+\frac{txy+t^2(ay^2+cx^2)}{1-4act^2}.
\]
Even if $y=0$, the coefficient at weight four contains
$4ac^2x^2$ in addition to $XY$. The coefficient at weight two
allows the simultaneous changes $a\mapsto a+\kappa x^2$ and
$c\mapsto c-\kappa y^2$. The coordinate changes below implement this
freedom while accounting for the higher terms that they introduce.
\end{remark}

\subsection{Changes of coordinates preserving the critical value}

For a polynomial $H(s,u)$ say that its bidegree is $(b,b)$ if each
monomial has weight $b$ in $s$ and weight $b$ in $u$ separately. In
particular, for $b>0$ it vanishes on both axes. Its Hamiltonian flow
\[
 \dot s=\partial_u H,\qquad \dot u=-\partial_s H
\]
preserves the axes as sets. We use only germs near the fixed origin,
shrinking the neighborhoods if necessary to reach time one.

\begin{lemma}\label{lem:balanced}
Transport all plaques, including their labels on the axes, by the
Hamiltonian flow of a polynomial of bidegree $(b,b)$, $0<b\le B$.
For each fixed pair of original labels the stationary value
\eqref{eq:stat} is unchanged through weight $B$. The potential terms of weight less than $b$
are unchanged. If the flow fixes both axes pointwise for all times
between zero and one, the changes at weight $b$
at time one are $H(p,u)$ in $F_p$ and $-H(s,q)$ in $G_q$.
\end{lemma}

\begin{proof}
Denote the transported potentials by $F^\tau,G^\tau$, normalized to
vanish at zero. Here $\tau$ denotes flow time and we follow the same
two plaques. They are still graphs locally by transversality to the
respective axes. At fixed argument they satisfy
\begin{equation}\label{eq:graphflow}
 \partial_\tau F^\tau(u)=H(\nabla F^\tau(u),u),\qquad
 \partial_\tau G^\tau(s)=-H(s,\nabla G^\tau(s)).
\end{equation}
For instance on $s=\nabla F^\tau(u)$ the material derivative gives
$\partial_\tau\nabla F^\tau=\partial_u H+\nabla^2 F^\tau\,\partial_s H$,
the gradient of the first right hand side. The other graph gives the
second formula, and vanishing on the axes fixes both constants.
Thus no term of weight less than $b$ changes. At weight $b$ only the
constant terms of the gradients enter on the right, which proves the
claim when the labels are fixed.

At the formal critical point put $a=\nabla F^\tau(Du)$, so $s=Da$ and
$u=\nabla G^\tau(s)$. By stationarity and \eqref{eq:graphflow} the time
derivative of the critical value is
\[
 H(a,Du)-H(Da,u)=t^b H(a,u)-t^b H(a,u)=0.
\]
All calculations use only the finite Taylor orders needed through $B$.
\end{proof}

A linear change $s_b\mapsto Ls_b$, $u_b\mapsto L^{-T}u_b$ also preserves
the critical value, by direct substitution since it commutes with $D$.
These changes are made after extracting the stationary values. There is
no need for them to preserve a normal form for the return map.

\subsection{Matching the two families}

\begin{proof}[Proof of Proposition~\ref{prop:leaf}]
Write $p'=h_s(p)$ and $q'=h_u(q)$ in the current coordinates on the
second side, and put primes on its potentials. The labels on the second
side change with the coordinates. Initially the coefficients of the two
stationary values agree through $B$ by Lemma~\ref{lem:stat}. The preceding
changes preserve this agreement.

Proceed in increasing order over the positive monoid elements $b\le B$.
Suppose all lower blocks have been identified, that $p'_{<b}=p_{<b}$
and $q'_{<b}=q_{<b}$, and that the two families of potential terms agree
at every weight below $b$ for every pair of corresponding labels. This
is vacuous at the first step. In \eqref{eq:oneweight} the two $R_b$ agree,
so
\begin{equation}\label{eq:compareweight}
 p_b\cdot q_b+f_{p,b}(q_{<b})+g_{q,b}(p_{<b})
 =
 p'_b\cdot q'_b+f'_{p',b}(q_{<b})+g'_{q',b}(p_{<b}).
\end{equation}

\emph{Identify the linear pairing.}
Restrict both labels to have all lower coordinates zero. Since the
two axis maps are homeomorphisms of germs and preserve the lower
coordinates, the corresponding restricted labels also range over
neighborhoods in the two restricted target axes. We get
\[
 p_b\cdot q_b=p'_b\cdot q'_b.
\]
Any linear relation among the $p_b$ gives the same relation among the
$p'_b$ by pairing with all $q'_b$. The converse follows by reversing
the roles. Consequently the two blocks have equal dimension and an
invertible linear map carries $p_b$ to $p'_b$ for all restricted labels.
The inverse transpose carries $q_b$ to $q'_b$. This includes the case
of a zero block. Make the dual linear change on the second side so that
$p'_b=p_b$ when $p_{<b}=0$ and $q'_b=q_b$ when $q_{<b}=0$.

\emph{Identify the coordinates for unrestricted labels.}
In \eqref{eq:compareweight} let only $q_{<b}$ vanish. Then
\[
 (p'_b-p_b)\cdot q_b=g_{q,b}(p_{<b})-g'_{q',b}(p_{<b}).
\]
Choose finitely many such $q$ with $q_b$ forming a basis. The right hand
sides show that $p'_b-p_b=U(p_{<b})$ for a vector polynomial of weight $b$
with no constant or linear terms. Interchanging the roles gives
$q'_b-q_b=V(q_{<b})$ of the same kind. Apply successively on the second
side the time-one maps for
\[
 -U(s_{<b})\cdot u_b,\qquad s_b\cdot V(u_{<b}).
\]
On the stable axis the first subtracts $U$ from the $b$-block and fixes
all other coordinates. It fixes the unstable axis pointwise because
$dU(0)=0$. The second acts analogously on the unstable axis, subtracting
$V$. The opposite graph terms can change as well. By
\eqref{eq:graphflow}, at weight $b$ the first shear adds
$U(s_{<b})\cdot q'_b$ to the second graph potential $G'$, with
$q'_b$ taken before subtracting $V$. The second shear adds
$p_b\cdot V(u_{<b})$ to $F'$, with $p_b$ already corrected.
By Lemma~\ref{lem:balanced} the lower terms are undisturbed.
We now have $p'_b=p_b$ and $q'_b=q_b$ for all labels.

\emph{Identify the nonlinear terms.}
In the new coordinates the remaining equality reads
\[
 f_{p,b}(q_{<b})-f'_{p',b}(q_{<b})
 =
 g'_{q',b}(p_{<b})-g_{q,b}(p_{<b}).
\]
The common value depends only on $p_{<b},q_{<b}$. It is a polynomial
$H(p_{<b},q_{<b})$ of bidegree $(b,b)$, with ordinary degree at least
two in each group in every monomial. Indeed the left side belongs for
each $p$ to a fixed finite-dimensional polynomial space in $q_{<b}$.
Evaluations at finitely many points of the open set of lower $q$-coordinates
span the dual of that space. At each such point the right side gives a
polynomial of weight $b$ in $p_{<b}$ with no terms of degree below two.
This proves the assertion even for arbitrary dependence of the original
plaques on their labels. The flow of $H(s_{<b},u_{<b})$ fixes both axes
pointwise. By Lemma~\ref{lem:balanced} its time-one map on the second
side adds $H(p_{<b},u_{<b})$ to the primed $F$ term at weight $b$ and
subtracts $H(s_{<b},q_{<b})$ from the primed $G$ term there. This closes
the induction.

After finitely many steps the two axis maps are identities in the
resulting coordinates. In particular each map and its inverse have the
chosen finite regularity near the periodic point. The passage between
the axes and the strong plaques in Section~\ref{sec:local} preserves
this regularity. For each order separately, forward iteration by the
period takes any given stable leaf point and a neighborhood in its
leaf into this local plaque. The conjugacy identity transports the
regularity back to that neighborhood. Use backward iteration on the
unstable leaf. As the order was arbitrary, the restrictions and their
inverses are smooth on the full strong leaves.
\end{proof}
\section{Uniform estimates and global regularity}\label{sec:global}

We now prove Theorem~\ref{thm:main}. Proposition~\ref{prop:leaf} gives
smoothness on individual periodic leaves. The estimates below use a
fixed time of the flow, independent of all periods. In particular, the
sizes and derivatives of the normal form charts need no uniform bounds.

\subsection{Plaque coordinates}
Use the strong stable foliation first. Write $e_x$ for a parametrization
of a plaque centered at $x$ by a ball about zero in $E^s_x$, with
$De_x(0)$ the inclusion. Take graphs in exponential coordinates over
$E^s_x$ along the complementary flow and unstable directions. Write
$e'_y$ for the analogous charts in the target. We use a common positive
radius in each manifold, bounds for every fixed order of plaque
derivatives and continuity of the charts in each finite $C^k$ topology
in local continuous frames. The inverse charts on the plaques are
restrictions of smooth coordinate projections with uniform derivative
bounds.

We recall why the uniformity here follows from the stable manifold
construction (see also \cite[Theorem~6.1.1]{FH} for the local
manifolds). Equip the splitting with a continuous orthogonal metric
giving the flow generator unit length. For a sufficiently large fixed
time, the local maps along a forward orbit in exponential coordinates
have the form
\[
 (s_j,v_j)\longmapsto
 (L_j s_j,M_j v_j)+R_j(s_j,v_j),\qquad
 \|L_j\|\le a<1,\qquad \|M_j^{-1}\|\le 1,
\]
where $v_j$ is in the complementary directions, $R_j$ vanishes to
second order and the smooth maps have uniform derivative bounds on a
common ball. Fix $a<\lambda<1$. In the space of sequences
$z_j=(s_j,v_j)$, $j\ge0$, with norm
$\sup_j\lambda^{-j}|z_j|$, the linear map
\[
 z\longmapsto\big(s_0,(z_{j+1}-(L_j s_j,M_j v_j))_{j\ge0}\big)
\]
has uniformly bounded inverse, by forward summation in $s$ and
backward summation from infinity in $v$. The geometric series have
ratios at most $a/\lambda$ and $\lambda$, respectively. The map
$z\mapsto(R_j(z_j))_j$ is smooth on a small ball of this space with
uniform bounds at each order, by the componentwise derivative formula
and $\lambda^{mj}\le\lambda^j$ for $m\ge1$. Its derivative is
uniformly small there. Thus prescribing $s_0$ and solving the orbit
equations gives a smooth graph $v_0=v_0(s_0)$ with uniform bounds
on a common ball, by contraction and implicit differentiation.
These graphs are local strong stable plaques by exponential convergence
and local uniqueness. Continuity in $C^1$ and the uniform higher
bounds give continuity in each finite order on a smaller ball by
compactness. The argument with reversed time gives the unstable charts.

The conjugacy sends strong stable leaves to strong stable leaves by
the convergence characterization and uniform continuity in both
directions. On a fixed sufficiently small closed ball $D_r$ define
\[
 H_x=(e'_{h(x)})^{-1}\circ h\circ e_x .
\]
All maps are defined on slightly larger balls and have a common
modulus of continuity $\omega$ on $D_r$. Indeed, uniform continuity
puts the image of each such disk in a small foliation box. Its paths
stay in a single plaque since the intersection of a leaf with the box
has at most countably many transverse coordinates. Shrinking the disks
uniformly then puts their images in the centered target charts, where
the coordinate projections are uniformly Lipschitz.

\subsection{Bounds independent of the orbit}
Fix $T>0$ large and, if necessary, decrease $r$ so that
\[
 A_x=e_{\varphi^T x}^{-1}\circ\varphi^T\circ e_x,\qquad
 \sup_{x,D_r}\|DA_x\|\le\theta<1 .
\]
This is possible by contraction at the centers and uniform control
of the charts. In particular $A_x(D_r)\subset D_{\theta r}$.
Writing
\[
 B_x=(e'_{h(x)})^{-1}\circ{\varphi'}^{-T}
                  \circ e'_{h(\varphi^T x)},
 \qquad H_x=B_x\circ H_{\varphi^T x}\circ A_x ,
\]
we need $B_x$ only near the arguments in this identity. For fixed
$T$ it is defined on a uniform neighborhood of zero, by reducing
the target radius for its input and then $r$. All derivatives of $A_x$
and $B_x$ of each fixed order are uniformly bounded there. Let $L$
bound $\|DB_x\|$. Choose any integer $k\ge2$ large enough that
$L\theta^k<1/2$.

For one periodic orbit $\mathcal O$ put
\[
 M_i=\sup_{x\in\mathcal O,\ s\in D_r}\|D^iH_x(s)\|
 \qquad(1\le i\le k).
\]
These numbers are finite. Indeed, on a short time interval about a
point of the orbit, flow the centered plaques back to its strong stable
leaf. After decreasing the interval, the resulting disks lie in a
larger compact plaque there, where smoothness follows from
Proposition~\ref{prop:leaf}. The time maps and plaque coordinate
changes have bounded derivatives on these disks. A finite cover of
$\mathcal O$ suffices. The resulting bounds may depend on $\mathcal O$.

In the order-$k$ chain rule the only term involving $D^kH_{\varphi^T x}$
has one factor $DB_x$ and $k$ factors $DA_x$. Since
$\varphi^T x\in\mathcal O$, taking suprema gives
\begin{equation}\label{eq:uniform-chain}
 M_k\le L\theta^k M_k+
 C_k\sum_{(i_1,\ldots,i_m)}
                   M_{i_1}\cdots M_{i_m},
\end{equation}
where the finite sum has $1\le i_j<k$ and $\sum_j i_j\le k$.
The constant and list of terms are independent of the orbit.

Suppose $M_k$ tends to infinity along a sequence of orbits.
For $0<\delta<r/2$ and $1\le i<k$, Taylor's formula gives
\[
 M_i\le C_{k,d}\delta^{-i}
                 \big(\omega(\delta)+\delta^k M_k\big).
\]
Indeed, at any point $s\in D_r$ subtract $H_x(s)$ and take the
Taylor polynomial through order $k-1$. On the ball of radius
$\delta/2$ about $(1-\delta/(2r))s$, contained in
$D_r\cap D_\delta(s)$, this polynomial is bounded by the expression
in parentheses up to a fixed factor. Rescale by $\delta$. The
derivatives at the rescaled base point are bounded by a constant
times the supremum on that ball by equivalence of polynomial norms,
uniformly since the rescaled center is at distance at most $1/2$.
Set $\delta=c M_k^{-1/k}$ for any fixed $c>0$. Then
\[
 \limsup \frac{M_i}{M_k^{i/k}}\le C_{k,d}c^{k-i}.
\]
Letting $c$ decrease to zero shows that each product in
\eqref{eq:uniform-chain} is $o(M_k)$, contradicting $L\theta^k<1/2$.
This bounds $M_k$ over all periodic orbits. Since $k$ can be arbitrarily
large, the same Taylor estimate gives uniform bounds at every order.

\subsection{Completion of the proof}
The smooth invariant contact volume has full support. Recurrence and
the Anosov closing lemma \cite[Theorem~5.3.10]{FH} therefore give
dense periodic points. In local continuous frames, $H_{x_j}$ converges
uniformly to $H_x$ when periodic centers $x_j$ tend to $x$. The
order-$(k+1)$ bounds give compactness in $C^k$ on the smaller disk
$D_{r/2}$. Uniqueness of the continuous limit gives the same uniform
$C^k$ bounds there for every $x$. This holds for every $k$, and
reversing time gives the result on strong unstable plaques.

Parametrizing weak stable plaques by $(s,t)\mapsto\varphi^t e_x(s)$
for small $s,t$, we have
$h(\varphi^t e_x(s))={\varphi'}^t e'_{h(x)}(H_x(s))$.
Thus $h$ is uniformly smooth on weak stable plaques as well.
The weak stable and strong unstable foliations are continuous,
transverse and have uniformly smooth plaques. Applying Journ\'e's
regularity lemma \cite[Theorem, p.~187]{J} to local coordinate
components gives smoothness of $h$. The same argument applies to
$h^{-1}$.

Finally $h$ carries the flow generator to the target generator and
its differential takes each strong bundle to its counterpart. Each
contact form takes value one on its generator and annihilates the
strong bundles by invariance and contraction. These subspaces span
the tangent space together with the generator, so $h^*\alpha'=\alpha$.
This proves Theorem~\ref{thm:main}. \hfill$\square$
\section{Marked lengths, Liouville currents and volume}\label{sec:application}

For a closed Riemannian manifold $(N,g)$ of negative curvature and
dimension $n$, let $\pi$ be the footpoint projection of the unit tangent
bundle $SN$ and let $\alpha_g(v)(Z)=g(v,d\pi(Z))$ be its canonical contact
form. The space of oriented geodesics of the universal cover carries the
reduced symplectic form $\Omega_g$, whose pullback to $S\widetilde N$ is
$d\alpha_g$. The \emph{Liouville current} of $g$ is the measure
$|\Omega_g^{n-1}|/(n-1)!$ on this space. A conjugacy is \emph{strict
contact} if it preserves the contact forms. It \emph{respects the marking}
given by an isomorphism $\Psi$ of fundamental groups if it has a
$\Psi$-equivariant lift to the unit tangent bundles of the universal
covers.

\begin{corollary}\label{cor:mls}
Let $(N,g)$ and $(N',g')$ be closed connected smooth Riemannian
manifolds of strictly negative sectional curvature and dimension
$n\ge2$. Suppose an isomorphism $\Psi:\pi_1(N)\to\pi_1(N')$ satisfies
\[
 \ell_{g'}(\Psi\gamma)=\ell_g(\gamma)
 \qquad\text{for every nontrivial }\gamma\in\pi_1(N),
\]
where $\ell$ is the length of the closed geodesic in the indicated
free homotopy class, counting iterates.
Then the unit speed geodesic flows admit a smooth strict contact
conjugacy respecting the marking. On the spaces of oriented geodesics
of the universal covers, the map on endpoint pairs induced by $\Psi$
is a smooth symplectomorphism for the canonical reduced forms.
It carries the full Liouville current of $g$ to that of $g'$.
In particular
$\operatorname{Vol}_g(N)=\operatorname{Vol}_{g'}(N')$.
\end{corollary}

Here smoothness on the geodesic spaces refers to their quotient
smooth structures. No differentiability of the boundary map in
visual sphere coordinates is assumed. Hamenst\"adt
\cite[Theorem~A]{Ha99} obtained volume equality assuming a $C^1$
Anosov splitting on one side. The application here does not require
this hypothesis and makes no claim of an isometry of the bases.

\begin{proof}
Write $g^t,{g'}^t$ for the geodesic flows. We recall the marked
conjugacy construction \cite{Ha92} to specify the lift used below.
The manifolds are aspherical, so the marking is realized by a
homotopy equivalence, which together with a homotopy inverse may be
chosen smooth. An equivariant lift is a quasi-isometry and induces
a boundary homeomorphism $f:\partial\widetilde N\to\partial\widetilde N'$
intertwining deck actions by $\Psi$. The classical geodesic orbit
equivalence has a lift
$F:S\widetilde N\to S\widetilde N'$ carrying each oriented line with
endpoints $(\xi_-,\xi_+)$ onto the line with endpoints
$(f\xi_-,f\xi_+)$, preserving the direction. We use the
$\Psi$-equivariant version with H\"older quotient map, as in
\cite[Construction~2.1, Theorem~2.38 and \S2.3.2]{Butt}.
Indeed the initial projection to the indicated line is equivariant
and the averaging in that construction only shifts points along it.
The length ratio bounds there can both be taken equal to one.
Only existence is used, with no need for the uniform geometric
estimates of Proposition~2.41 of that paper.

Alternatively, given the continuous marked orbit equivalence from
the projection and averaging construction, one may obtain the
H\"older property by \cite[Theorem~7.3.3]{FH}. Approximate on the
quotient within the injectivity radius and lift the short homotopy
from the original equivariant lift. The new lift is equivariant and
uniformly close to the original one. Along each lifted orbit its
projection to the base stays a bounded distance from the original
parametrized line in both time directions. It therefore has the same
ordered ideal endpoints. In particular this replacement preserves
the marking.

For clarity, write $F(g^t v)={g'}^{t+c(t,v)}F(v)$ on the covers.
The excess time $c$ is an additive cocycle descending to $SN$.
For bounded $t$ it is H\"older in $v$ uniformly, by reading time
differences in smooth flow boxes for short times and using additivity.
On a lifted closed orbit, $g^T v=\gamma v$ implies
$ {g'}^{T+c(T,v)}F(v)=(\Psi\gamma)F(v)$, so $c(T,v)=0$ by the marked
length hypothesis. Thus $c(t,v)=u(g^t v)-u(v)$ for a continuous
function $u$ on $SN$ by Liv\v{s}ic's theorem. Indeed, with
$b(v)=\int_0^1 c(s,v)\,ds$, additivity gives
\[
 \int_0^t c(1,g^s v)\,ds=c(t,v)+b(g^t v)-b(v).
\]
Apply \cite[Theorem~7.2.1]{FH} to $c(1,\cdot)$ and subtract $b$
from the transfer function. The geodesic flow is transitive by
recurrence, closing and \cite[Theorem~6.2.11]{FH}.
Consequently $\widetilde h(v)={g'}^{-u(v)}F(v)$, using the lifted
$u$, intertwines the flows with their original time. It is bijective
on each oriented line and on the set of such lines. By equivariance
it induces a continuous bijection of the compact unit tangent bundles,
hence a homeomorphism.

The Reeb flows of $\alpha_g$ and $\alpha_{g'}$ are the geodesic flows,
which are Anosov by negative curvature. By Theorem~\ref{thm:main} the conjugacy is
smooth with smooth inverse and preserves these forms. This carries
over to its lift. On $S\widetilde N$ the geodesic action of
$\mathbb R$ is free and proper since each unit speed geodesic
minimizes on every interval. The quotient map $q$ to the oriented
geodesic space is a smooth submersion, and $d\alpha_g$ is basic
with kernel the flow direction. Thus $q^*\Omega_g=d\alpha_g$ defines
a symplectic form there, and likewise for $g'$. The map
$\bar h=f\times f$ on distinct endpoint pairs and its inverse are
smooth by local sections of the quotient maps. Since
$q'\widetilde h=\bar h q$, pulling back by $q$ gives
$\bar h^*\Omega_{g'}=\Omega_g$ by injectivity of submersion pullback.
In particular the invariant measures
$|\Omega_g^{n-1}|/(n-1)!$ and $|\Omega_{g'}^{n-1}|/(n-1)!$
correspond exactly. These are the Liouville currents in our
convention. The same holds after passage to unoriented geodesics
since the endpoint map commutes with exchanging the endpoints.

Finally, on $SN$ the density
$|\alpha_g\wedge(d\alpha_g)^{n-1}|/(n-1)!$ is Riemannian base
volume times the round area density on each unit sphere. In normal
coordinates at a base point with $v$ the last coordinate vector,
$\alpha_g=dx_n$ and $d\alpha_g=\sum_{i<n}dv_i\wedge dx_i$ there.
Thus the total mass is
$\operatorname{area}(S^{n-1})\operatorname{Vol}_g(N)$.
Preservation of the contact form gives equality of these masses
and hence of the base volumes.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}
\bibitem{BLW}
A.~Banyaga, R.~de la Llave and C.~E.~Wayne,
Cohomology equations near hyperbolic points and geometric versions
of Sternberg linearization theorem,
\emph{J. Geom. Anal.} \textbf{6} (1996), 613--649.
\href{https://doi.org/10.1007/BF02921624}{doi:10.1007/BF02921624}.

\bibitem{DA}
I.~D'Ambrosio, Marked length spectrum rigidity holds outside a set
of infinite codimension, preprint (2026).
\href{https://zenodo.org/records/25591651}{Zenodo 25591651}.

\bibitem{FO}
J.~Feldman and D.~Ornstein, Semi-rigidity of horocycle flows over compact
surfaces of variable negative curvature,
\emph{Ergodic Theory Dynam. Systems} \textbf{7} (1987), no.~1, 49--72.
\href{https://doi.org/10.1017/S0143385700003801}{doi:10.1017/S0143385700003801}.

\bibitem{GRH1}
A.~Gogolev and F.~Rodriguez Hertz,
Smooth rigidity for higher-dimensional contact Anosov flows,
\emph{Ukrainian Math. J.} \textbf{75} (2024), 1361--1370.
\href{https://arxiv.org/abs/2206.06449}{arXiv:2206.06449}.

\bibitem{GRH3}
A.~Gogolev and F.~Rodriguez Hertz,
Smooth rigidity for 3-dimensional volume preserving Anosov flows
and weighted marked length spectrum rigidity.
\href{https://arxiv.org/abs/2210.02295}{arXiv:2210.02295}.

\bibitem{GRH}
A.~Gogolev and F.~Rodriguez Hertz,
Symplecto-rigidity and bootstrap for Anosov symplectomorphisms
and contact Anosov flows (2026).
\href{https://arxiv.org/abs/2609.10769}{arXiv:2609.10769}.

\bibitem{Ha93}
U.~Hamenst\"adt, Regularity of time-preserving conjugacies for contact
Anosov flows with $C^1$-Anosov splitting,
\emph{Ergodic Theory Dynam. Systems} \textbf{13} (1993), 65--72.

\bibitem{Butt}
K.~Butt, Quantitative marked length spectrum rigidity,
\emph{Geom. Topol.} \textbf{29} (2025), no.~8, 3995--4054.
\href{https://doi.org/10.2140/gt.2025.29.3995}{doi:10.2140/gt.2025.29.3995}.

\bibitem{FH}
T.~Fisher and B.~Hasselblatt, \emph{Hyperbolic flows},
Lecture Notes in Mathematical Sciences, vol.~16,
Graduate School of Mathematical Sciences, The University of Tokyo, 2018.
\href{https://www.ms.u-tokyo.ac.jp/publication/docs/lecturenotes16-hasselblatt.pdf}{Lecture notes}.

\bibitem{Ha92}
U.~Hamenst\"adt, Time-preserving conjugacies of geodesic flows,
\emph{Ergodic Theory Dynam. Systems} \textbf{12} (1992), no.~1, 67--74.

\bibitem{Ha99}
U.~Hamenst\"adt, Cocycles, symplectic structures and intersection,
\emph{Geom. Funct. Anal.} \textbf{9} (1999), no.~1, 90--140.
\href{https://arxiv.org/abs/dg-ga/9710009}{arXiv:dg-ga/9710009}.

\bibitem{J}
J.-L.~Journ\'e, A regularity lemma for functions of several variables,
\emph{Rev. Mat. Iberoamericana} \textbf{4} (1988), no.~2, 187--193.
\end{thebibliography}
\end{document}